\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks,allcolors=blue!45!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={The GHZ distillation rate of the Bell triangle},pdfauthor={Yan Ru Pei},pdfkeywords={GHZ distillation, quantum networks, Bell pairs, separable operations, strong converse}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\mathrm F}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks
\title{The GHZ distillation rate of the Bell triangle}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 23, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24489254}{DOI 10.5281/zenodo.24489254}}}
\begin{document}
\maketitle
\begin{abstract}
Three parties share a Bell pair on each edge of a triangle. We prove that the optimal asymptotic rate for distilling three-party Greenberger--Horne--Zeilinger (GHZ) states is $3/2$ per triangle under local operations and classical communication, without auxiliary shared entanglement. For $n$ triangles and a target of $m$ GHZ states, every trace-preserving separable channel has squared fidelity at most $\min\{1,2^{3n/2-m}\}$. The known spanning-tree protocol gives the optimal deterministic yield $\lfloor3n/2\rfloor$ for every $n$. For even $n$, local padding or discarding then attains the fidelity bound for all $m$. When $m/n\to R>3/2$, the optimal squared fidelity under either class of operations decays with base-two exponent $R-3/2$ per triangle. The converse follows by bounding the GHZ overlap of each product Kraus operator and summing over the outcomes of the channel.
\end{abstract}

\section{From pairwise to three-party entanglement}

A Bell triangle gives each pair among three parties one shared maximally entangled qubit pair. The parties want to convert these resources into copies of the common state $(\ket{000}+\ket{111})/\sqrt{2}$ by local operations and classical communication (LOCC). Two Bell pairs on a path suffice for one GHZ state. Two triangles pack three such paths, giving a rate of $3/2$. Across any one-party cut, however, each triangle has two ebits and each GHZ state has one. The three bipartite bounds thus allow a rate of two. Murray et al. recorded this gap in their analysis of pairwise independent quantum networks \cite[Sec.~VIII, Fig.~3]{mbc}. Bhattacharya conjectured that the lower endpoint was optimal \cite[p.~113]{thesis}.

The distinction between keeping all outcomes and postselecting a rare outcome is consequential on this network. Vrana and Christandl obtained asymptotic rate two under stochastic LOCC, where the success probability need only be positive and may tend to zero \cite[Thm.~1 and Sec.~3]{vc}. Takeoka et al. stated the $3/2$ rate for the trace-preserving problem as a special case of a network formula \cite[Eq.~(5)]{tkr}. The authors withdrew that preprint after identifying an unresolved issue with Proposition~11. Trushechkin, Kampermann and Bru\ss{} announced network bounds for GHZ and key distillation in a conference abstract \cite{dpg}. The abstract gives no triangle rate. A related result of Neumann et al. gives $3/2$ for conference key when all local quantum measurements precede communication \cite[Thm.~4 and Rem.~1]{nkb}.

We prove the converse for trace-preserving separable channels, a class containing LOCC. Such a channel has a representation by product Kraus operators, one for each branch. The triangle tensor bounds how large each of its GHZ-diagonal amplitudes can be. A second bound comes from that branch's probability. Combining the two before summing over branches makes trace preservation enter the estimate.

\section{A finite-block fidelity bound}
For positive integers $D,d$ write the normalized input and target as
\begin{equation}
 \ket{T_D}=D^{-3/2}\sum_{i,j,k=1}^D\ket{i,j}_A\ket{j,k}_B\ket{k,i}_C,
 \qquad \ket{G_d}=d^{-1/2}\sum_{s=1}^d\ket{s,s,s}.
 \label{states}
\end{equation}
Each local input has dimension $D^2$. A separable channel from these inputs to three $d$-dimensional outputs has a Kraus representation $K_t=A_t\otimes B_t\otimes C_t$ with $\sum_t K_t^\dagger K_t=I$. This includes adaptive LOCC, shared classical randomness, local ancillas and local discards. Limits of LOCC channels on these finite-dimensional spaces obey the same fidelity bound by continuity.

\begin{theorem}\label{finite}
For every trace-preserving separable channel $\Lambda$, the squared fidelity with the target satisfies
\begin{equation}
 F=\bra{G_d}\Lambda(\ket{T_D}\!\bra{T_D})\ket{G_d}\le \min\{1,D^{3/2}/d\}.
 \label{main}
\end{equation}
\end{theorem}
\begin{proof}
Fix a branch $K=A\otimes B\otimes C$. Put $p=\|K\ket{T_D}\|^2$, $w=\Tr(K^\dagger K)$ and $z_s=\bra{s,s,s}K\ket{T_D}$. Reshape row $s$ of $A,B,C$ into matrices $X,Y,Z$, with entries $X_{ij}=A_{s,ij}$, $Y_{jk}=B_{s,jk}$ and $Z_{ki}=C_{s,ki}$. Equation~\eqref{states} gives
\[
 |z_s|=D^{-3/2}\lvert\Tr(XYZ)\rvert
 \le D^{-3/2}\|X\|_{\Frob}\|Y\|_{\Frob}\|Z\|_{\Frob}.
\]
Here $\|\cdot\|_{\Frob}$ is the Frobenius norm. The inequality follows by Cauchy--Schwarz on the entries of $X$ and $YZ$, and submultiplicativity of that norm. Write $a_s,b_s,c_s$ for these three row norms. Derksen computed the spectral norm of the unnormalized matrix multiplication tensor as one \cite[Cor.~1.15]{derksen}. For normalized rows the displayed estimate is also the rank-one case of the triangle quantum Finner inequality \cite[Thm.~1]{renou}. Here the estimate applies to each product row.

H\"older's inequality with exponents $(3,3,3)$ and the identity $w=\|A\|_{\Frob}^2\|B\|_{\Frob}^2\|C\|_{\Frob}^2$ now give
\begin{equation}
 \left(\sum_s|z_s|^{2/3}\right)^3
 \le D^{-3}\left(\sum_s a_s^2\right)\left(\sum_s b_s^2\right)\left(\sum_s c_s^2\right)
 =D^{-3}w. \label{row}
\end{equation}
The diagonal vectors $\ket{s,s,s}$ are orthonormal, so $\sum_s|z_s|^2\le p$. Write each $|z_s|$ as $(|z_s|^{2/3})^{3/4}(|z_s|^2)^{1/4}$. H\"older's inequality with exponents $(4/3,4)$ combines the two bounds into
\begin{equation}
 \left|\sum_s z_s\right|^4\le\left(\sum_s|z_s|^{2/3}\right)^3\sum_s |z_s|^2
 \le D^{-3}wp. \label{branch}
\end{equation}
Dividing the square root of \eqref{branch} by $d$ bounds the branch contribution $|\bra{G_d}K\ket{T_D}|^2$. Completeness gives $\sum_t p_t=1$ and $\sum_t w_t=\Tr I=D^6$. Cauchy--Schwarz on the branch index gives
\[
 F\le\frac{1}{dD^{3/2}}\sum_t\sqrt{w_t p_t}\le
 \frac{\sqrt{D^6\cdot1}}{dD^{3/2}}=\frac{D^{3/2}}d .
\]
The additional bound $F\le1$ follows from normalization.
\end{proof}

If a protocol accepts only a subset of branches, let $P>0$ be its success probability and $F_{\rm cond}$ its conditional squared fidelity. The accepted branches contribute $PF_{\rm cond}$ to the overlap, with $\sum_{\rm acc}p_t=P$ and $\sum_{\rm acc}w_t\le D^6$. The same Cauchy--Schwarz estimate gives $PF_{\rm cond}\le D^{3/2}\sqrt{P}/d$, or
\begin{equation}
 P F_{\rm cond}^2\le D^3/d^2 . \label{herald}
\end{equation}

\section{Exact yield and strong-converse exponent}
Let $F^*_{n,m}$ be the supremum of squared fidelity for conversion of $n$ qubit Bell triangles to $m$ qubit GHZ states. The result below holds for either unassisted LOCC or trace-preserving separable channels.

\begin{corollary}\label{rate}
The deterministic exact yield is $\lfloor3n/2\rfloor$ and the vanishing-error distillation rate is $3/2$. For each $R>3/2$ and each integer sequence $m_n/n\to R$,
\[
 \lim_{n\to\infty} -\frac1n\log_2 F^*_{n,m_n}= R-\tfrac32 .
\]
\end{corollary}
\begin{proof}
Set $D=2^n$ and $d=2^m$ in Theorem~\ref{finite}. For achievability, consider Bell pairs on a two-edge path. Their common endpoint holds bits $x,y$ and measures their parity $h=x\oplus y$. Within either parity sector the endpoint maps $\ket{x,x\oplus h}$ to $\ket{x}$ and the party holding $y$ flips its bit if $h=1$. Both outcomes give one exact GHZ state. In two triangles each edge is available twice, so one can take one path centered at each party. A final unpaired triangle supplies one more path. This constructs $k=\lfloor3n/2\rfloor$ copies, and \eqref{main} rules out $k+1$ exact copies.

For $m\le k$ one may discard surplus copies. For $m\ge k$ embed $G_{2^k}$ in the first $2^k$ target labels at each party. Its squared overlap is $2^{k-m}$, hence
\[
 2^{\lfloor 3n/2\rfloor-m}\le F^*_{n,m}\le\min\{1,2^{3n/2-m}\}
 \qquad (m\ge\lfloor3n/2\rfloor).
\]
The endpoints coincide for even $n$. At rates above $3/2$ their base-two logarithms differ by at most half a bit, which gives the stated exponent. In particular the squared fidelity tends to zero at every such rate.
\end{proof}

\paragraph{Acknowledgment and AI assistance.}
The author's question about tensor networks was prompted by Anthropic's manuscript on arithmetic circuit lower bounds \cite{anthropic}. Under the author's direction, OpenAI Codex developed the quantum argument and drafted this paper. Separate AI sessions checked the proof and searched for precedents.

\end{document}